\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={The structure of rational distance sets on curves},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}

\newcommand{\spn}{\operatorname{span}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\usepackage{enumitem}
\setlist[enumerate]{leftmargin=2.1em,nosep,label=\textup{(\roman*)}}
\newcommand{\PP}{\mathbb P}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries The structure of rational distance sets on curves\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.0, 3 January 2027
\end{center}

\noindent\textbf{Abstract.}
Every geometrically integral curve in $\R^d$ containing an infinite rational distance set has genus zero and degree at most $(d+1)^{O(d^2)}$, unconditionally. We bound the degree by interpolating at forms with repeated roots. In any $N$-dimensional projective linear system of forms, the sum of the degrees of all components of the locus of $a$-th powers is bounded in terms of $N$ alone, uniformly in the degree, the number of variables and $a\ge2$. Consequently the dimension spanned by any family of rational functions is bounded in terms of the dimension spanned by their $a$-th powers. On the real image of the normalization, one quadratic square condition suffices for the points of the curve alone. All additional points together impose at most two quadratic conditions in total. Two distinct conditions force a genus-one parameter curve, already for a line and two points in the plane. The genus obstruction comes from evaluating a signed distance at a point and its complex conjugate. For $d\le9$ at most $\lfloor(d+1)/2\rfloor$ distinct geometrically integral curves in $\R^d$ can each contain infinitely many points of the same rational distance set, and this is sharp. In larger dimensions the number is at most $(d+2)(3d-8)/24$. The conformal images are disjoint even over $\C$. We also give a sharp dimension bound under stated arithmetic hypotheses for integer distance sets of small diameter.

\section{The curves and their parameters}

A \emph{rational distance set} in $\R^d$ is a set in which every two points are at rational distance. Put a line through infinitely many points of such a set. A point outside the line, at height $b$ above the foot $a$, puts the condition
\[
                    (t-a)^2+b^2\ \text{is a rational square}
\]
on the points of the line, in a suitable coordinate $t$. With one point off the line the parameter curve is a conic. A second point can raise its genus to one. We show that this example describes the full range of possible parameter curves in arbitrary dimension.

Solymosi and de Zeeuw \cite{SdZ} proved that the only irreducible plane curves supporting an infinite rational distance set are lines and circles. In higher dimensions Qiu \cite{Qiu} constructed examples in affine general position. Zhang and Yang \cite[Proposition~4.2]{ZY} showed that a rational distance set with Zariski closure of dimension at most one can be enlarged, up to a finite exceptional set, using maps from curves of genus zero or one. Their global covering theorem assumes weak Bombieri--Lang. A classification in dimension three by Myles-Math-Research \cite[Theorem~1]{Space} gives degrees five and nine for nonplanar curves. Desai \cite[Remark~7.3]{Desai} asks about covering a set by finitely many curves. We bound the degree of every individual curve carrying an infinite subset without a global covering hypothesis. We also bound the number of all such curves for a given set. The argument in \cite{Space} uses the two lines in a plane section of the conformal quadric. We treat the geometric genus without restricting the dimension.

\begin{theorem}\label{th:main}
Let $C$ be a geometrically integral real algebraic curve in $\R^d$ containing an infinite rational distance set. Its smooth projective normalization is a projective line. Under the conformal embedding
\[
                 x\longmapsto [1:x:\norm{x}^2]
\]
the projective closure has degree congruent to $2$ modulo $4$. The map from the normalization to this closure is an injective immersion on real points. Put $D_j=3^j2^{j+2}j!$. Both the ordinary projective degree and the conformal degree are at most
\begin{equation}\label{eq:explicit}
                         (2D_{d+1})^d .
\end{equation}
\end{theorem}

The congruence concerns the conformal image. Ordinary projective degree can change when a different point is chosen at infinity. The real image of the normalization, which we will call the \emph{real branch} of the conformal curve, includes limits at infinity. In Section~\ref{sec:degree} we show that it exhausts the real points of the conformal curve.

Use an affine frame from a rational distance set $S$, with the squared Euclidean metric represented by a rational positive definite form $q$. Include a point $\infty$ at infinity. For any curve meeting $S$ infinitely often we obtain a parameter $t\in\mathbb P^1$ and a map over $\Q$ to the conformal curve. Call a point of $S\cup\{\infty\}$ \emph{external} to this branch if it is outside the real image just defined.

\begin{theorem}\label{th:arithmetic}
Suppose $S$ meets a geometrically integral curve $C$ in infinitely many points. In the frame above, the following assertions hold.
\begin{enumerate}
\item The points of $S$ on the real branch of $C$ have rational parameters. Keeping all external points, one can include every finite point of that branch with rational parameter satisfying
\[
                  Q_1(t),\ldots,Q_k(t)\ \text{rational squares},
                  \qquad 0\le k\le 2 ,
\]
where the $Q_j$ are pairwise nonproportional positive definite rational binary quadratics. Each external point gives one of these conditions, including $\infty$ when it is external. In particular, with only points on the branch and $\infty$ to retain, at most one condition is needed.
\item The simultaneous square-root cover has degree $2^k$. It is rational for $k\le1$ and has genus one and positive rank for $k=2$. Every nonconstant parametrization from a smooth projective geometrically integral curve over $\Q$ on which these square roots are rational functions factors through the cover. All three values of $k$ occur.
\item Each of the $k$ classes of external points lies on a conformal sphere of dimension at most $d-2$, or consists of a single point. If every $d+1$ points of $S$ are affinely independent and no $d+2$ lie on a sphere, at most $2d$ points of $S$ lie off the branch, or at most $2d-1$ if $\infty$ is external.
\end{enumerate}
\end{theorem}

We regard binary quadratics as forms in homogeneous coordinates. Changing a rational representative multiplies a value by a square. A conformal sphere is a round sphere or an affine plane completed by $\infty$, with zero-dimensional spheres allowed. In dimension one the whole conformal line is already the branch and there are no external points.

The genus assertion in Theorem~\ref{th:main} follows from a sign obstruction. After inversion at a suitable point we write squared distance as $G(t,s)^2$ with $G$ a real skew rational function on the product of the normalization with itself. The square root is closely related to the one in \cite[Lemma~3]{Space} and \cite[Lemma~4.1 and Proposition~4.2]{ZY}. We construct it directly with a prescribed sign at a real pole. On the complement of the real locus, the expression
\[
                              -iG(z,\bar z)
\]
is real. It changes sign under conjugation and, away from a finite set, has neither zeros nor poles. Hence the real locus separates the complex curve. A different use of the sign on the real locus forces it to have just one component. These two requirements exclude genus one.

The degree bound has a different source. Imagine testing a family of binary forms of degree $2m$ for squares. The discriminant has degree $4m-2$, but at a square it vanishes to order at least $m$. Their ratio stays bounded. If the discriminant vanishes identically on a family, we must first remove the generic square factors. Section~\ref{sec:degree} shows how to do this even at specializations where the factorization changes. The difficulty in bounding all components is to find one equation that makes progress on many of them. We choose the equation by interpolation, then charge the components it misses against a Hilbert function. The components left uncut have less than half the total degree at that step. This gives a uniform bound for the span of roots in a space of rational functions (Corollary~\ref{cor:span}). For a bivariate polynomial, we can bound the rank of its coefficient matrix in terms of the rank for any one of its powers (Corollary~\ref{cor:rank}).

Section~\ref{sec:many} treats several components simultaneously. We give the exact maximum number of lines and circles carrying infinite subsets of the same rational distance set. To extend the count to arbitrary curves through dimension nine, we first show that no two of their conformal images can meet even at a complex point. This makes the planes associated to different curves distinct. Together with a rank restriction from the two types of space curves in \cite{Space}, it rules out short cycles in a graph encoding the external points. In higher dimensions we count the new bivectors contributed by each curve. Section~\ref{sec:diam} applies the classification to integer distances. The results for curves through Section~\ref{sec:many}, except for the global covering corollary, are unconditional.

\section{A signed distance on the normalization}\label{sec:sign}

\subsection{The rational frame}

Translate a point of $S$ to the origin. Let $v_1,\ldots,v_r$ be a basis of the resulting span taken from the translated set. The Gram matrix and all inner products with the basis vectors are rational by polarization. Thus $S$ has rational coordinates in this frame, and the metric is given by a rational positive definite quadratic form $q$. We write $q(x,y)$ for its polar inner product. We will work in this span. A curve meeting $S$ infinitely often lies in it, since a proper closed subset of an integral curve is finite.

In the frame just chosen, the curve is defined over $\Q$. Indeed, in each degree, vanishing at the rational points in question is a system of rational linear equations. A finite subsystem has the same kernel. These kernels give the homogeneous ideal of the projective closure after extension of scalars.

Let $T$ be the smooth projective normalization and $X$ its vector of affine coordinate functions. All but finitely many of the points in question are smooth with rational preimage. Denote an infinite set of such preimages by $A$. By Faltings' theorem \cite{Fal}, $T$ has genus zero or one. For $b\in A$ put
\[
                              f_b=q(X-X(b)).
\]

\begin{lemma}\label{lem:branch}
For any family of nonzero rational functions on $T$ that simultaneously take nonzero square values at infinitely many rational points for each finite subfamily, the union of the geometric odd-order supports is empty in genus one and has size at most four in genus zero.
\end{lemma}

\begin{proof}
For a finite list, adjoin square roots over the open where all functions are units. This finite étale cover has a connected component with infinitely many rational points. It is geometrically integral by smoothness, connectedness and the existence of a rational point. Its smooth completion has genus at most one. Over each point where some order is odd, all ramification indices are even, so the total ramification there is at least half the degree. Riemann--Hurwitz gives the bounds, first for the list and then for the union.
\end{proof}

\begin{lemma}\label{lem:inversion}
There is an $a\in A$ such that the map
\[
                    Y(t)=\frac{X(t)-X(a)}{f_a(t)}
\]
satisfies
\begin{equation}\label{eq:skew}
        q(Y(t)-Y(s))=G(t,s)^2,\qquad G(t,s)=-G(s,t),
        \qquad G\in\Q(T\times T).
\end{equation}
The map $Y$ is birational onto its image. On $T(\R)$ its only pole is $a$, of order one.
\end{lemma}

\begin{proof}
The family $f_b$ satisfies Lemma~\ref{lem:branch}. Pass to an infinite subfamily with the same odd-order support. For a fixed member $f_c$ the divisors
\[
                         \tfrac12\operatorname{div}(f_b/f_c)
\]
give two-torsion classes in the geometric Jacobian. Pass to an infinite subfamily on which the class is fixed, and take $a$ in this subfamily. For every $b$ in it the half divisor of $f_b/f_a$ is principal. A rational divisor principal over $\overline\Q$ is principal over $\Q$, by base change for its space of sections. The remaining scalar is a rational square by evaluation at a third point of $A$. Hence $f_b/f_a$ is a square over $\Q(T)$.

Inversion is its own inverse after translation. At $a$ the differential of $X$ is nonzero and $q$ is positive definite, giving a simple pole of $Y$. There is no other real preimage of $X(a)$ since it is smooth. At a real pole of $X$ the leading vector is real and nonzero, so $f_a$ has twice the pole order and $Y$ extends by zero. This proves the last assertions.

For each remaining $b\ne a$,
\begin{equation}\label{eq:invert}
 q(Y(t)-Y(b))=\frac{f_b(t)}{f_a(t) f_a(b)}
\end{equation}
is a square in $\Q(T)$. We explain why the signs can be chosen rationally in $b$. Use a rational local parameter $u$ at $a$. The coefficient of $u^{-2}$ in the left side is a fixed nonzero rational square $\gamma^2$, the norm squared of the leading vector of $Y$. Choose each root with leading term $\gamma/u$. Their poles are bounded by the same divisor $D$, the pointwise maximum of the pole divisors of the coordinates of $Y$.

In the finite-dimensional space $H^0(T,\mathcal O(D))$, expansion at $a$ through any order greater than $\deg D$ is injective. Fix a rational linear left inverse on the space of these Laurent coefficients, extending it linearly off the image. For a variable $s$, compute the formal square root of $q(Y(t)-Y(s))$ through that order starting with $\gamma/u$. Each new coefficient is obtained by dividing a known expression by $2\gamma$. The coefficients are therefore rational functions of $s$ over $\Q$. Applying the left inverse gives a finite sum of products of rational functions in the separate variables. Its square agrees with the required function at infinitely many $s=b$, hence identically. Along the diagonal the squared distance has order two, since at a general real point $q(X')>0$ and inversion is regular with invertible derivative there. The root has a simple zero, so interchange of the variables acts by $-1$.
\end{proof}

\subsection{The real locus}

\begin{proposition}\label{prop:real}
The curve $T$ has genus zero.
\end{proposition}

\begin{proof}
Suppose first that $T(\R)$ has a component missing $a$. Take a general real $s$ on this component. The real meromorphic function $G(t,s)$ has no poles there, by \eqref{eq:skew}. Its only zero there is $s$, by positive definiteness and birationality, and this zero is simple. This is impossible on a circle. Thus $T(\R)$ is connected.

Next suppose that $T(\C)\setminus T(\R)$ is connected. Removing finitely many points still leaves it connected. Off such a finite set, the function
\[
                   h(z)=-iG(z,\bar z)
\]
is continuous, real and nonzero. Indeed the separate-variable expression in Lemma~\ref{lem:inversion} excludes only finitely many poles. Reality follows from skew symmetry, and
\[
                     h(z)^2=4q(\operatorname{Im}Y(z)).
\]
If $Y(z)$ is real and $z$ is nonreal, the two distinct points $z,\bar z$ have the same image. There are only finitely many such pairs by birationality. But $h(\bar z)=-h(z)$, contradicting constancy of the sign on the remaining connected set.

The one real circle therefore separates the compact orientable surface $T(\C)$. Its two sides are exchanged by conjugation. Each closed side is an orientable surface of some genus $g'$ with one boundary circle. Doubling gives genus $2g'$. Since the genus is at most one, it is zero. The rational point $a$ identifies $T$ with $\PP^1_{\Q}$.
\end{proof}

\section{The conformal curve}\label{sec:lift}

On $\Q^{r+2}$ use the bilinear form of signature $(1,r+1)$ given by
\[
 B((a,v,b),(c,w,e))=ae+bc-2q(v,w).
\]
Put $Z_x=(1,x,q(x))$ and $Z_\infty=(0,0,1)$. Then
\[
             B(Z_x,Z_y)=q(x-y),\qquad B(Z_x,Z_\infty)=1.
\]
The null quadric consists over $\R$ of these projective points. We choose positive representatives on the side $a+b>0$. Two distinct such rays have strictly positive pairing. Orthogonal real null vectors are proportional.

\begin{proposition}\label{prop:forms}
Take the point $a$ of Lemma~\ref{lem:inversion} and write $A_0=X(a)$. There is a presentation of the conformal map by a vector $P$ of rational binary forms without common zero, of degree $2m$, and a rational skew biform $K$ of bidegree $(m,m)$ with
\begin{equation}\label{eq:polar}
 B(P(t),P(s))=K(t,s)^2,\qquad
 B(P(t),Z_{A_0})=L(t)^2
\end{equation}
for a rational binary form $L$. The integer $m$ is odd. The vector $P(t)$ is positive on every real nonzero input.
\end{proposition}

\begin{proof}
Take any coprime homogeneous presentation $P$ of the map $[Z_X]$. The degree of these forms is the degree of the conformal curve by birationality. It is even. Indeed the sum of the first and last entries of $P$ never vanishes on the real unit circle of parameters. An odd degree would give opposite signs at antipodal points.

The span $V$ of the vectors $P(t)$ is nondegenerate. It contains a vector of positive square, obtained from two distinct positive null rays. The orthogonal complement of such a vector is negative definite. Thus $B(P(t),P(s))$ has no vertical or horizontal factor, even over $\C$. For instance a vertical factor would give a nonzero $P(t_0)$ in $V_{\C}\cap V_{\C}^\perp$.

Put $F(t)=B(P(t),Z_{A_0})$. The inversion identity gives
\[
                B(P(t),P(s))=F(t)F(s)G(t,s)^2 .
\]
Orders on vertical fibers show that every zero of $F$ has even order. Rescale $P$ by a rational constant so that $F=L^2$. In particular $P$ is positive, first at a real point with $L\ne0$ and then everywhere by continuity. The product $L(t)L(s)G(t,s)$ is a rational section of bidegree $(m,m)$ with regular square, so is regular and gives $K$. Equivalently one may factor in an affine polynomial ring and homogenize. For a general real $t$, the form $K(t,s)$ has just one real zero, at $s=t$, by positivity and birationality. It is simple. All remaining zeros occur in conjugate pairs, proving oddness of $m$.
\end{proof}

\begin{proposition}\label{prop:immersed}
The map $[P]$ is immersive and injective at real parameters, in the sense that its restriction to $\PP^1(\R)$ is an injective immersion. A real point of this image rational over $\Q$ has rational parameter.
\end{proposition}

\begin{proof}
On either open half of $\PP^1(\C)$ cut out by the real circle, the real function $-iK(z,\bar z)$ has a constant weak sign. Here one may use a local homogeneous representative of $z$, since changing it rescales the function by a strictly positive factor. Indeed its square is $-B(P(z),\overline{P(z)})$. For a complex null vector $U=u+iv$, we have $B(u,u)=B(v,v)$ and $B(u,v)=0$. Thus $B(U,\bar U)\le0$, with equality exactly when $[U]$ is real. By birationality this happens at only finitely many nonreal parameters, which do not disconnect either half.

Near a real image point choose a rational affine chart of the null quadric with a real point at infinity different from that point. For the original infinity one may use $Z_x$ directly. To bring the original infinity into an affine chart, interchange the first and last coordinates. In the chosen chart write $P(z)=\lambda(z)Z_{W(z)}$. At a parameter $z_0$ mapping to this real point, $\lambda(z_0)\ne0$ and
\begin{equation}\label{eq:real}
               (-iK(z,\bar z))^2
                   =4|\lambda(z)|^2 q(\operatorname{Im} W(z)).
\end{equation}
Use a real local coordinate $w$ at a real $z_0$. Write
\[
 W(z)=W(z_0)+v w^j+O(w^{j+1}),\qquad 0\ne v\in\R^r .
\]
By \eqref{eq:real} the leading homogeneous term of $-iK(z,\bar z)$ is a nonzero real multiple of $\operatorname{Im}(w^j)$. This follows by taking the two polynomial square roots of the leading term of the square. If $j>1$, this term takes both signs in an open half-plane, a contradiction. This proves immersion.

If two distinct real parameters had the same image, the function $K(t,s)$ would have a simple zero in the first variable at this pair, by immersion and positive definiteness. The real implicit function theorem would give an arc of distinct pairs with the same image, contrary to birationality.

Finally, a nonreal parameter mapping to a real point must be ramified. Indeed if $W'(z_0)\ne0$, then $\operatorname{Im}(W'(z_0)w)$ is a nonzero real linear map in the two real coordinates of $w$. The right side of \eqref{eq:real} has order exactly two, so the left side is the square of a function with a nonzero real linear term. This changes sign within the same half of the parameter sphere. Now a real preimage of a rational point is algebraic. Each of its conjugates is unramified and maps to the same point. All are therefore real, and by injectivity they coincide.
\end{proof}

This proves Theorem~\ref{th:main} apart from \eqref{eq:explicit}. The choice of rational metric and affine frame does not change the degree assertion. Indeed an affine isometry between two such coordinate descriptions extends to a linear change on the conformal lifts by expanding the squared norm of the translated vector.

\section{Uniform degree bounds}\label{sec:degree}

The integer $m$ in \eqref{eq:polar} occurs on both sides of the problem. The conformal degree is $2m$, and we test points by asking which binary forms of degree $2m$ are squares. Writing out the square condition by elimination would introduce equations whose degrees depend on $m$. We use the order of vanishing of a discriminant to remove that dependence.

\subsection{Powers in a linear system}

Let $S_M$ be the space of complex homogeneous polynomials of degree $M$ in any fixed positive number of variables. Fix integers $a\ge2$ and $M>0$ with $a\mid M$. Given independent $G_0,\ldots,G_N\in S_M$, put
\[
 G_x=\sum_{i=0}^N x_iG_i,\qquad
 \Sigma=\{x\in\PP^N:[G_x]=[U^a]\text{ for some }[U]\in\PP(S_{M/a})\}.
\]
This is closed since taking powers is a projective morphism. We use reduced varieties and count the degrees of components of all dimensions. Write
\[
 D_N=3^N 2^{N+2}N!,\qquad L_N=1+\lceil N\log_2 D_N\rceil,\qquad
 T_N=(1+L_N D_N)^N .
\]

\begin{theorem}\label{th:powers}
The sum of the degrees of the irreducible components of $\Sigma$ is at most $T_N$. For each $h$-dimensional component $Y$ we have $\deg Y\le D_N^{N-h}$.

More generally, for every irreducible closed $Y\subset\Sigma$ of dimension $h$ there are at most $N-h$ homogeneous equations of degrees at most $D_N$, vanishing on $Y$, such that every component of their common zero set containing $Y$ lies in $\Sigma$. For real data and $Y$ defined over $\R$ these equations may be taken real.
\end{theorem}

The bounds are uniform in the number of variables, the degree and the exponent. In particular, $\Sigma$ is defined set-theoretically by equations of degrees at most $T_N$. Indeed, to separate a point outside $\Sigma$ from an $h$-dimensional component, project to $\PP^{h+1}$ so that the fiber at that point misses the component. A general projection has this property by dimension, is finite on the component and gives a hypersurface of degree at most its degree. Pull back the equation and take the product over the components. For $\Sigma=\varnothing$ we use the constant equation $1=0$.

For a closed set $Z$ let $H_Z(s)$ be the dimension of the restrictions to $Z$ of homogeneous polynomials of degree $s$. The key estimate controls how many independent conditions power points impose, even on a parameter variety with singularities.

\begin{lemma}\label{lem:interpolate}
Let $X\subset\PP^N$ be irreducible of dimension $k\ge1$ and degree $e$, with $X\not\subset\Sigma$. For every integer $s\ge0$,
\begin{equation}\label{eq:hilbpower}
                  H_{X\cap\Sigma}(s)<4 e(s+1)^{k-1}.
\end{equation}
\end{lemma}

\begin{proof}
First reduce to binary forms. Take $x^*\in X\setminus\Sigma$. Some irreducible factor of $G_{x^*}$ occurs with multiplicity not divisible by $a$. Choose a smooth nonzero point of its zero set off the other factors and a transverse vector there. There are at least two variables, since in one variable every such form is a power. Also choose $N+1$ evaluation points at which the matrix of values of the $G_i$ is invertible. By interpolation choose a polynomial path of degree at most $N+2$ passing through the evaluation points at distinct times and having the prescribed value and derivative at one further time. Homogenize its entries to the same degree $N+2$ and substitute into every $G_i$. Independence persists, all powers remain powers, and the prescribed transverse contact keeps the form at $x^*$ from becoming a power. It is therefore enough to prove the inequality for the resulting binary system, whose power locus contains the original one.

At the general point of $X$ factor the binary form up to scale as
\[
              G_x=H^a\prod_{j=1}^{a-1}R_j^j,
              \qquad R=\prod_{j=1}^{a-1}R_j.
\]
Here $R$ is squarefree. At a root of multiplicity $b$, the factor $H$ receives multiplicity $\lfloor b/a\rfloor$ and $R_j$ receives one if $b\equiv j\bmod a$. These rules are invariant under Galois, so the projective factors are defined over $\C(X)$. Their degrees are fixed at the general point. Put $r=\deg R$. We have $r\ge2$: $r=0$ would give a power, and a single residual root would contradict $a\mid M$.

Take the closure $\Gamma$ of the graph of the factors $[H],[R_1],\ldots,[R_{a-1}]$ in the product of $X$ and the corresponding projective spaces. Its projection $p$ to $X$ is finite and birational. Indeed the displayed factorization persists everywhere, and a nonzero binary form has only finitely many factorizations of the prescribed degrees up to scale. Write $A=p^*\mathcal O_X(1)$ and let $L_H,L_j$ be the hyperplane bundles of the factors, in additive notation. Multiplication has no base points, so
\[
                        A=aL_H+\sum_{j=1}^{a-1}jL_j .
\]
The discriminant of $R$ is a nonzero section of $(2r-2)\sum_j L_j$. Multiply by general coordinate sections of the factors with the necessary exponents to get an effective divisor $E$ in $|(2r-2)A|$. The exponents are nonnegative by the last identity.

Over a point of $\Sigma$, every root of $R$ has multiplicity at least two. Indeed a simple root of $R$ would contribute just one nonzero residue $j$ modulo $a$ to the multiplicity in $G_x$. Hence the two partial derivatives of $R$ have a common factor of degree at least $r/2$. Their Sylvester matrix has corank at least $r/2$, and its determinant is the discriminant up to a nonzero constant. After constant row operations at least $\lceil r/2\rceil$ rows vanish at the point. Thus a local equation of $E$ belongs to the $\lceil r/2\rceil$-th power of the maximal ideal at every point over $X\cap\Sigma$, even when $\Gamma$ is singular.

Choose $H_{X\cap\Sigma}(s)$ points of $X\cap\Sigma$ whose evaluations on forms of degree $s$ are independent. The system of degree-$s+1$ hypersurfaces through them has no further base points. To see this, use degree-$s$ forms interpolating the coordinate vectors of the chosen evaluations. If one is nonzero at a proposed additional point, multiply it by a linear form vanishing at its own interpolation point and nonzero at the additional point. If they all vanish there, subtract from a form nonzero there its interpolant, and multiply by a linear form nonzero there.

Pull this system back to $\Gamma$. Its base set is finite. Cut by $k-1$ general members, meeting $\Gamma$ and $E$ properly at each step. This leaves a curve cycle of class $((s+1)A)^{k-1}$ on $\Gamma$ with no component contained in $E$. Each marked point upstairs lies on at least one component by the dimension theorem. On the normalization of such a component the order of the pulled-back equation of $E$ is at least $r/2$ there. Counting just one lift and one branch per interpolation point gives
\[
 \frac r2 H_{X\cap\Sigma}(s)\le E\cdot((s+1)A)^{k-1}
                 =(2r-2)(s+1)^{k-1}e.
\]
Here $A^k=e$ by birationality. This also covers $k=1$, with no auxiliary cuts. Division by $r/2$ proves \eqref{eq:hilbpower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:powers}]
After $i$ equations of degrees $d_1,\ldots,d_i$ write $V$ for their common zero set, and put
\[
           k=N-i,\qquad \sigma=\sum_{\nu=1}^i(d_\nu-1).
\]
When $k\ge1$, the degree for our next equation is
\[
                         s=\max\{2\sigma,2^{k+3}k!\}.
\]
All degrees so chosen are at most $D_N$. In fact the first is $b=2^{N+3}N!$ and after $i\ge1$ steps we have $\sigma\le 3^{i-1}b$, by induction. Thus subsequent degrees are at most $2\cdot3^{i-1}b$ for $i<N$.

For any nonempty union $A$ of $k$-dimensional irreducible components of $V$, of total degree $e_A$, the estimate of Chardin and Philippon \cite[Corollaire~3]{CP} gives
\begin{equation}\label{eq:lowercut}
 H_A(s)\ge e_A\binom{s-\sigma+k}{k}
        \ge e_A\frac{(s+1)^k}{2^k k!}>8e_A(s+1)^{k-1}.
\end{equation}
The chosen components are isolated and of the expected codimension $i$. The estimate allows other components of larger dimension. For $i=0$ the first inequality is equality.

First fix one $Y$ as in the theorem. Start with $V=\PP^N$ and consider only components containing $Y$. Among these, those not contained in $\Sigma$ have dimension $k$ at each step: this holds initially and is preserved by cutting each of them properly. For each such $X$ the upper estimate of Lemma~\ref{lem:interpolate} and the lower estimate \eqref{eq:lowercut} give a form of degree $s$ vanishing on $X\cap\Sigma$, hence on $Y$, but not on all of $X$. In the full space of forms vanishing on $Y$, avoid the finitely many proper subspaces of forms vanishing on any of the components under consideration. A real choice is possible for real data, as the real forms then span the complex space. This gives the next equation. When $k=\dim Y$, every remaining component through $Y$ of this dimension equals $Y$. This proves the local assertion. If $Y$ is a component of $\Sigma$, it is now a component of the intersection, so B\'ezout gives $\deg Y\le D_N^{N-\dim Y}$.

To bound the sum, we need to find equations for many components at once. The difficulty is that a form vanishing on $X\cap\Sigma$ may vanish on another component of $V$ identically. We show that a single equation can leave less than half the total degree uncut.

Organize the intersections in a tree. Assign all components $Y$ of $\Sigma$ to the root $\PP^N$. At depth $i$ we require that each assigned $Y$ lie in $V$ and that every component of $V$ containing it have dimension $k=N-i$. Record and remove the assigned $Y$ of dimension $k$: they are themselves components of $V$. If any assignments remain, let $A_1$ be the union of all components of $V$ containing one of them. None is contained in $\Sigma$ by maximality of the assigned $Y$.

Given a nonempty $A_j$, choose a general form $F_j$ of degree $s$ vanishing on $A_j\cap\Sigma$. Let $A_{j+1}$ be the union of components of $A_j$ on which $F_j$ vanishes identically. These are precisely the components on which every such form vanishes. Consequently, when $A_{j+1}\ne\varnothing$,
\[
 \begin{aligned}
 8\deg(A_{j+1})(s+1)^{k-1}
  &< H_{A_{j+1}}(s)\le H_{A_j\cap\Sigma}(s)\\
  &\le\sum_{X\text{ component of }A_j} H_{X\cap\Sigma}(s)
      <4\deg(A_j)(s+1)^{k-1}.
 \end{aligned}
\]
This proves the halving assertion. The initial degree is at most $D_N^i$ by B\'ezout, so the list has length at most $L_N$. The spaces from which we choose the forms are increasing. We may therefore take each $F_j$ to cut properly also every component cut properly at an earlier step of this list.

For each remaining $Y$, use the last $j$ for which $Y\subset A_j$. Then $F_j$ vanishes on $Y$ and cuts properly every component of $V$ containing $Y$. Here the use of the \emph{last} index prevents an excess component along $Y$. Assign $Y$ to the child $V\cap\{F_j=0\}$. The required dimension at the child follows from the hypersurface dimension theorem. There are at most $L_N^i$ nodes at depth $i$, each recording components of total degree at most $D_N^i$. Summing for $0\le i\le N$ gives at most $T_N$.
\end{proof}

\subsection{The span of roots}

Consider a collection of polynomials whose $a$-th powers span only $N+1$ dimensions. For $a$ sufficiently large in terms of $N$, Crăciun's independence theorem \cite[Theorem~3]{Craciun} applied to $N+2$ pairwise nonproportional polynomials shows that there are at most $N+1$ projectively distinct polynomials in the collection. At small exponents this number may be infinite: all squares of linear polynomials in one variable fit in three dimensions. We can still control the span of the roots.

\begin{corollary}\label{cor:span}
Let $(f_i)_{i\in I}$ be any family of rational functions in finitely many variables over $\C$. If the $f_i^a$ span a complex vector space of dimension $N+1$ for some $a\ge2$, then the $f_i$ span a space of dimension at most $T_N$.
\end{corollary}

\begin{proof}
It suffices to bound the span of each finite subfamily. Include functions whose powers form a basis, discard zeros, clear a common denominator and homogenize to a common positive degree. These operations preserve both dimensions. Apply Theorem~\ref{th:powers} to the space spanned by the resulting powers.

For each irreducible component $Y$ of $\Sigma$, let $Y'$ be its inverse image in the projective space of roots. The power map is finite and bijective onto its image, and has degree one there and on every subvariety, by uniqueness up to scale and characteristic zero. Thus $Y'$ is irreducible, and pulling back a hyperplane gives
\[
                    a^h\deg Y'=\deg Y,\qquad h=\dim Y .
\]
By the degree bound for a nondegenerate projective variety in its span, the vector space spanned by the cone on $Y'$ has dimension at most $h+\deg Y'$. This is at most $\deg Y$, since $a^h\ge h+1$. Sum over $Y$.
\end{proof}

Rationality of the ambient function field matters. For each $n$ there is a finite extension of $\C(t)$ containing $n$ square roots $\sqrt{t-c_i}$ for distinct constants $c_1,\ldots,c_n$. Their squares span at most two dimensions, while the roots are independent: the valuations at the $c_i$ give independent square classes, so each sign can be changed separately.

\begin{corollary}\label{cor:rank}
For a nonzero polynomial $K(t,s)$ in two groups of variables over $\C$, let $\rho(K)$ be the rank of the coefficient matrix with rows indexed by monomials in $t$ and columns by monomials in $s$. Equivalently it is the least number of terms $f_i(t)g_i(s)$ summing to $K$. If $\rho(K^a)=N+1$ with $a\ge2$, then
\[
                  \rho(K)\le D_N^{\max\{N-1,0\}} .
\]
\end{corollary}

\begin{proof}
As $s$ varies, the span of the polynomials $K(t,s)$ in $t$ has dimension $\rho(K)$ by interpolation, and similarly for $K^a$. If $N=0$, uniqueness of the projective root gives rank one. Otherwise, after homogenizing in $t$, the nonzero powers lie projectively in one positive-dimensional component of $\Sigma$ by irreducibility of the parameter space. The preceding argument bounds $\rho(K)$ by the degree of this one component.
\end{proof}

Taking $K(t,s)=f(ts)$ in two single variables turns $\rho(K)$ into the number of nonzero coefficients of $f$. For this special case the direct bound of Schinzel and Zannier \cite[Theorem~1]{SZ} is much sharper. The corollary allows arbitrary coefficient matrices.

\subsection{The real branch of the power locus}

The real points are essential in recovering the conformal curve. A complex component of the square locus on the null quadric could have larger dimension than its real part. We record the degree estimate used to handle this issue.

\begin{lemma}\label{lem:realdegree}
Suppose an irreducible complex projective curve $Z\subset\PP^N$, $N\ge2$, has a smooth real arc which, locally along the arc, is the real zero set of real equations of degrees at most $D$. Then
\[
                         \deg Z\le 2D(2D-1)^{N-2}.
\]
\end{lemma}

\begin{proof}
Pass to an affine chart and let $F$ be the sum of the squares of the equations there. Choose general real linear coordinates $x_1,\ldots,x_N$, shrinking the arc so that $x_1$ is a local coordinate. Off the critical set of $F$, the equations
\[
                   F_{x_3}=\dots=F_{x_N}=0
\]
define a set of complex dimension at most two. Indeed they require the direction of $dF$ to lie in a general projective line in the space of covectors. Intersect the image of the differential direction map successively with $N-2$ general hyperplanes, or use the incidence correspondence of points and lines through their images. For $N=2$ there are no equations. Each component meeting this open set has dimension at least two by the dimension theorem.

Let $W$ be the union of the closures of these two-dimensional components on which $F$ is not identically zero. Its degree is at most $(2D-1)^{N-2}$ by B\'ezout. We claim that the arc is contained in $W$. Through a point $p$ on the arc take the slice $x_1=x_1(p)$. In a small closed ball of this slice the only real zero of $F$ is $p$. The minimum on the boundary is strictly positive. For every sufficiently small $\epsilon>0$ the level $F=\epsilon$ in the ball is nonempty and compact, and lies in its interior. Choose a maximum of $x_2$ on this set. At a regular point of the sliced level the multiplier rule gives the displayed equations, and they also hold at a singular point of the sliced level.

The complex critical values of $F$ are finite in number since $F$ is constant on each irreducible component of its critical set in characteristic zero. Take $\epsilon$ tending to zero outside this finite set. The maximizing points belong to $W$ and converge to $p$. This proves the claim. Now $W\cap\{F=0\}$ has dimension at most one and contains the arc, hence contains $Z$ in its projective closure as a component. A final application of B\'ezout proves the bound.
\end{proof}

\begin{proof}[Degree bound in Theorem~\ref{th:main}]
Use the span $V$ from Proposition~\ref{prop:forms} and put $N=\dim V-1\le d+1$. We have $N\ge2$ because the null quadric contains a curve. The assignment
\[
                       x\longmapsto G_x(t)=B(P(t),x)
\]
is injective on $V_{\C}$ by nondegeneracy and spanning. Every point of the conformal curve is in its square locus by \eqref{eq:polar}. Conversely, let $[x]$ be a real null point of this square locus. The zero divisor of $G_x$ on $\PP^1$ is twice a conjugation-invariant divisor of odd degree $m$. This half-divisor has a real point $t$. Then $B(P(t),x)=0$, so the real null rays agree.

Apply Theorem~\ref{th:powers} with $a=2$ and $Y$ the conformal curve. Adjoin the null equation. Away from components missing a general point of $Y$ the real zero set is exactly the branch just identified. By Proposition~\ref{prop:immersed} it contains a smooth embedded arc, and we can choose it away from the finitely many singular points of $Y$. Lemma~\ref{lem:realdegree} gives
\[
                  2m=\deg Y\le 2D_N(2D_N-1)^{N-2}.
\]
Linear projection from the conformal model to the original projective closure does not increase degree. This proves both bounds.
\end{proof}

\section{The two quadratic conditions}\label{sec:quadratics}

Let $\widehat S=S\cup\{\infty\}$. Fix a curve as in Theorem~\ref{th:arithmetic} and use the presentation \eqref{eq:polar}. For each $y\in\widehat S$ write
\[
                          H_y(t)=B(P(t),Z_y).
\]
None of these sections vanishes identically. A real null ray cannot be orthogonal to two distinct real null rays.

\begin{lemma}\label{lem:anchors}
If $[Z_x]=[P(t)]$ with $x\in\widehat S$ and $t$ real, then $t$ is rational and $P(t)$ is a positive rational square times $Z_x$ in rational homogeneous coordinates. The form $H_x$ is a square over $\Q$. For every $y\in\widehat S$ the value $H_y(t)$ is a rational square.
\end{lemma}

\begin{proof}
Rationality of the parameter follows from Proposition~\ref{prop:immersed}. Pair $P(t)=\lambda Z_x$ with $Z_{A_0}$ when $x\ne A_0$. Both pairings in this equality, before multiplication by $\lambda$, are nonzero squares. This includes $x=\infty$. For $x=A_0$ pair instead with another $P(s)$ over a point of $S$. Now use \eqref{eq:polar} and the square pairings among the $Z_y$.
\end{proof}

For external $y$, $H_y$ is strictly positive on all real nonzero inputs. Its nonreal roots have total multiplicity $2m$, where $m$ is odd. Counting one root per conjugate pair with multiplicity gives an odd sum. Hence an odd number of conjugate pairs occur to odd order. All the $H_y$ satisfy Lemma~\ref{lem:branch} by Lemma~\ref{lem:anchors}, after division by the same even power of a linear form. It follows that each external $y$ has exactly one odd pair, with at most two different pairs in all.

Each pair is stable over $\Q$, so is cut out by a positive definite rational binary quadratic $Q_j$. Normalize $Q_j(a)=1$ using a fixed rational representative of $a$. We then have
\begin{equation}\label{eq:pair}
                        H_y=Q_j M_y^2
\end{equation}
for a rational binary form $M_y$. Indeed the equality holds up to a scalar by factorization and the scalar is a square by evaluation at $a$. Moreover $M_y$ has no real zero. This proves necessity of the indicated square conditions, including at points that are singular on the original model.

Conversely, at any rational parameter meeting the conditions, all pairings with the $Z_y$ are squares by \eqref{eq:pair} and Lemma~\ref{lem:anchors}. In particular the first coordinate $H_\infty$ of $P$ is a square. Where it is nonzero we may divide by this square to recover an affine point. All such points have rational distances to one another by \eqref{eq:polar}, and to every point retained. In fact, requiring compatibility just with $A_0$ and with one representative of each external class, counting the point at infinity, already forces the same conditions on rational parameters away from $a$. Pairing with $A_0$ first forces the affine denominator to be a square.

\subsection{Minimal parameter covers}

Divide each $Q_j$ by a fixed squared linear form and adjoin its square root over $\Q(t)$. The resulting smooth projective curve $W$ has degree $2^k$ over the parameter line because the pairs of roots are disjoint. These classes are independent even over $\C(t)$. At each of the $2k$ branch points the ramification index is two. Consequently
\[
                 2g(W)-2=2^k(k-2).
\]
There are infinitely many rational lifts, so the cases $k=0,1$ give rational curves and $k=2$ gives an elliptic curve of positive rank. The factorization assertion of Theorem~\ref{th:arithmetic} follows from inclusion of function fields. In particular an elliptic case cannot be replaced by a rational map giving square identities for all the required distances. Such identities force the square roots just described, using the pairing with $A_0$ and then \eqref{eq:pair}.

\subsection{The external spheres}

For a pair $p,\bar p$ put
\[
             N=\spn_{\R}\{\operatorname{Re}P(p),\operatorname{Im}P(p)\}.
\]
This subspace does not depend on the representative. All $Z_y$ in its class are orthogonal to $N$. If $[P(p)]$ is real, only this same null ray is possible. Otherwise $N$ is a negative definite two-plane, by the null-vector calculation in Proposition~\ref{prop:immersed}. Its orthogonal complement has signature $(1,r-1)$, and its projective null cone is a conformal sphere of dimension $r-2$. In the affine chart this follows by eliminating the quadratic term between two linear equations on $Z_y$. If the sphere contains infinity the two equations are already affine linear.

Under the general-position assumption the affine span is $\R^d$. Every $d+2$ distinct lifts from $\widehat S$ are linearly independent. For a selection containing infinity this is affine independence of $d+1$ points. Otherwise dependence would give a hyperplane or a sphere containing the points, by a linear equation on $Z_y$. A class in a vector space of dimension $d$ thus contains at most $d$ points, counting infinity if present. This proves Theorem~\ref{th:arithmetic}.

\subsection{A line with two points off it}\label{sec:example}

Take the horizontal line in the plane and the points $(0,1)$ and $(3/4,1)$. Their mutual distance is $3/4$. The conditions for a point $(x,0)$ are
\begin{equation}\label{eq:line}
             y^2=x^2+1,\qquad z^2=(x-3/4)^2+1 .
\end{equation}
The branch pairs are distinct. The smooth completion of this biquadratic cover has genus one and four rational points over infinity, since the two polynomials are monic quadratics. To verify positive rank put $u=8x-3$. The functions
\[
                          X=u^2,\qquad Y=64u yz
\]
map the curve to
\[
                   Y^2=X(X^2+110X+5329).
\]
Each point over infinity maps to the origin of this elliptic curve. The point $(0,1,5/4)$ maps to $(9,-240)$. Its double has $X$-coordinate $26896/225$ by the tangent formula. On the integral short Weierstrass model obtained with $X'=9X+330$ and $Y'=27Y$, this coordinate still has denominator divisible by five. The Nagell--Lutz theorem proves infinite order. Taking one point at infinity as origin, the morphism is a homomorphism, so the curve in \eqref{eq:line} also has positive rank. Its infinitely many affine rational points give infinitely many distinct $x$, automatically at rational distances on the line. For another explicit example one may take $x=-119/120$, for which $|y|=169/120$ and $|z|=241/120$. Retaining both, one, or neither of the off-line points gives $k=2,1,0$, respectively.

\section{Several curve components}\label{sec:many}

\begin{theorem}\label{th:many}
Let $C_1,\ldots,C_b$ be distinct geometrically integral curves each meeting a rational distance set $S\subset\R^d$ in infinitely many points. The projective conformal images are pairwise disjoint over $\C$. The enlargements in Theorem~\ref{th:arithmetic} can be made simultaneously. In particular if the Zariski closure of $S$ has dimension one, $S$ can be enlarged to a rational distance set consisting of a finite set and images of rational points of the indicated degree-one, degree-two and degree-four covers.
\end{theorem}

\begin{proof}
Use a single frame throughout. Let $P_i$ be the presentations constructed above. For $i\ne j$ consider the biform
\[
                   B_{ij}(t,s)=B(P_i(t),P_j(s)).
\]
We claim that it has the form
\begin{equation}\label{eq:cross}
                   B_{ij}(t,s)=Q_{ij}(t)Q_{ji}(s)K_{ij}(t,s)^2 ,
\end{equation}
where $Q_{ij}$ is one of the quadratics for $C_i$ and $Q_{ji}$ one for $C_j$, and $K_{ij}$ is rational over $\Q$.

Indeed, specialize $s$ at the infinitely many rational parameters over points of $S$ on the second branch outside the first curve. By Lemma~\ref{lem:anchors} and \eqref{eq:pair}, the odd support in $t$ is a single pair in a fixed finite list. Any irreducible factor over $\C$ depending on both variables must have even multiplicity. Otherwise a general specialization gives simple zeros of that factor away from the list and from all other factors, by separability and the nonvanishing of the corresponding resultants. The pure factors in $t$ of odd multiplicity must then give exactly one of the allowed pairs. Interchange the two curves to obtain the other pair. Unique factorization over $\Q$ gives \eqref{eq:cross} up to a scalar, and evaluating at two distinct points of $S$ on the two branches shows that the scalar is a square.

Suppose that the conformal images shared even one complex point, represented by $P_i(a)=\lambda P_j(b)$. Then
\[
                 B_{ij}(a,s)=\lambda K_j(b,s)^2
\]
is nonzero as a polynomial, by nondegeneracy on the span of $P_j$. Thus $Q_{ij}(a)\ne0$. But \eqref{eq:cross} gives odd multiplicity at the roots of $Q_{ji}(s)$, a contradiction. The same formula gives square pairings between every two enlarged branches. As the affine denominators are squares, simultaneous enlargement follows.
\end{proof}

\subsection{The rank of the pairing with a space curve}\label{sec:rankspace}

Write $n=d+1$, so the ambient signature is $(1,n)$. We allow a larger frame than the affine span. Let $V_i$ be the span of $P_i$ and let $N_i^j\subset V_i$ be the negative two-plane given by the roots of $Q_{ij}$ in Section~\ref{sec:quadratics}. The exceptional case of a single possible external point is excluded by the whole second branch. The following three facts will be used.
\begin{enumerate}
\item $N_i^j\perp V_j$.
\item For fixed $i$ there are at most two choices of $N_i^j$.
\item Planes belonging to distinct first indices are distinct.
\end{enumerate}
The last assertion uses disjointness over $\C$. The complex null directions of a negative two-plane form precisely the pair of points from which it was constructed. This also explains why it matters to work on the conformal quadric.

A line or circle gives a \emph{round} component, with $\dim V_i=3$. Every other component has $\dim V_i\ge5$. Indeed, a subspace of dimension at most four cuts out a conformal sphere of dimension at most two. Invert at a point of $S$ on this branch and remove the center. Distances are divided by the product of the distances to the center, so remain rational. The resulting curve is planar, and the theorem of Solymosi and de Zeeuw \cite{SdZ} applies. Inversion preserves roundness.

\begin{lemma}\label{lem:five}
If $\dim V_i\le 5$, the pairing of $V_i$ with any other $V_j$ has rank one.
\end{lemma}

\begin{proof}
The rank is positive and at most $\dim V_i-2$ by the plane $N_i^j$. It equals the coefficient rank of $B_{ij}$, since the two parametrizations span. Cancel all common factors in each variable separately. This preserves rank and leaves a square up to a scalar by \eqref{eq:cross}. For rank two, the two resulting maps to projective lines would be nonconstant. A general point on the second would cut a nonempty reduced fiber on the first, contrary to even multiplicity.

Suppose the rank is three, so $\dim V_i=5$. The two systems after cancellation give spanning maps to dual projective planes. Each image is a conic. In fact the moving lines from the second map avoid any prescribed finite set of points of the first curve for general parameter. In particular they avoid singularities and the branch values of the map to the normalization. Since all intersections are even, the lines fill the dual curve. A general tangent of a nonlinear plane curve in characteristic zero has a single contact of order two. To see uniqueness, differentiate $\lambda x=0$ along a moving tangent $\lambda$ at $x$. The equations $\lambda x=\lambda' x=0$ recover $x$ at a general smooth point of the dual curve. Contact of order greater than two would make the differential of the tangent map vanish, as seen in local graph coordinates. Thus the intersection degree is two.

Use now the classification of space curves in \cite[Theorems~1 and~8]{Space}. Inverting within the conformal three-sphere of $V_i$ at a point of $S$ on the branch gives a nonplanar space curve with an infinite rational distance set. The conformal lift is unchanged up to a projective isometry. We need only the following two real types of coordinate spaces. They can be read from the coefficients in $s$ of $K_i(t,s)^2$ since the pairing on $V_i$ is nondegenerate.

In degree ten the kernel, up to a nonzero scalar, is
\[
 K_i(t,s)=(t-s)\big((t^2+4ts+s^2)^2+(3+t^2s^2)^2\big)
\]
by \cite[(2)]{Space}. There is only one independent quadric on the lift. Here is a small minor verifying the assertion. Take the coefficients of $1,s,s^2,s^3,s^5$ of the displayed kernel squared, dividing them respectively by $1,2,81,192,12$, and call them $w_0,\ldots,w_4$. Form the rows $w_a w_b$ for $0\le a\le b\le4$ in lexicographic order, dropping $w_4^2$. Their coefficient matrix in the columns $0,1,\ldots,12,14$ has determinant $10$ modulo $11$. This gives rank at least fourteen, and the ambient null equation gives equality. The projected conic would give a quadric of rank three on the lift, independent of the null equation of rank five.

In degree six take a complex coordinate $t$ with real locus $|t|=1$. As in \cite[\S6.2]{Space}, the kernel is proportional to
\[
            (t-s)(t^2+3ts+s^2).
\]
The coordinate space is therefore $\langle 1,t,t^3,t^5,t^6\rangle$, in degree six. The three sections for our conic have the form
\[
                  H\,\langle f^2,fg,g^2\rangle ,
\]
with $f,g$ coprime homogeneous forms of the same degree. The common divisor $H$ is $Q_{ij}$ times a square, up to scalar. The square root of that square, taken in the original real coordinates, has no real zero and hence has even degree. As $f,g$ are independent, it follows that $H$ is quadratic and $f,g$ are quadratics.

Write $H=h_0+h_1t+h_2t^2$. The coefficient of $t^2$ in $Huv$, as a bilinear form in the coefficients of quadratics $u,v$, has matrix
\[
                  \begin{pmatrix}h_2&h_1&h_0\\ h_1&h_0&0\\ h_0&0&0\end{pmatrix}.
\]
It vanishes on the whole plane spanned by $f,g$, so its determinant $-h_0^3$ is zero. Reversing the coefficients and using the missing power $t^4$ gives $h_2=0$. Thus $H$ is proportional to $t$. Each $u$ in the pencil satisfies $u_0u_1=u_1u_2=0$, so this two-dimensional pencil is $\langle1,t^2\rangle$. The projected map is the conic parametrization in $t^2$. Every real point of this conic is attained on $|t|=1$, since the involution on $t^2$ is $z\mapsto1/\bar z$. A real tangent from the second curve has a real contact, contrary to strict positivity on the two real branches.
\end{proof}

\subsection{The sharp count through dimension nine}\label{sec:sharp}

\begin{theorem}\label{th:sharp}
Let $c$ count the round components and let $e$ count those with $\dim V_i=5$. Put $n=d+1$ and $h=b-c-e$. Then
\[
     2c+4e\le n,\qquad 2c+4e+5\le n\quad\text{if }h>0 .
\]
For $d\le9$ we have $2b\le n$. In every dimension $d\ge1$ there are examples with $b=c=\lfloor n/2\rfloor$.
\end{theorem}

For the examples use the circles in orthogonal two-planes in Section~\ref{sec:examples}, taking all finite subsets of the infinite list of primes there and omitting the dilation. In odd dimension use also the remaining line. Distances between points from different finite lists are rational by using the union of the lists.

\begin{proof}
In each round $V_i$ the planes $N_i^j$ have a common negative unit vector $v_i$. In the absence of any other component choose an arbitrary such vector. These $v_i$ are mutually orthogonal. The orthogonal complement $H$ of their span has signature $(1,f)$ with $f=n-c$. Each round $V_i$ leaves a plane $L_i=V_i\cap H$ of signature $(1,1)$. All other $V_j$ lie in $H$.

On the exterior square of $H$ use the form
\[
 \langle x\wedge y,z\wedge w\rangle
                  =B(x,z)B(y,w)-B(x,w)B(y,z).
\]
Its negative index is $f$, by diagonalizing $B$. By Lemma~\ref{lem:five} the exterior squares of the $L_i$ and of the five-dimensional $V_i$ are mutually orthogonal, and orthogonal to every remaining $\bigwedge^2 V_j$. Their negative indices are one and four respectively. If $h>0$ any one remaining exterior square contributes a further index of at least five. This proves the first two bounds.

Assume $n\le10$ and $h>0$. If $e>0$, then $h=1$. Indeed, let $V_0$ be five-dimensional. For two further spaces $V_j,V_k$ of dimensions $m_j,m_k\ge6$, the subspaces they have in $V_0^\perp\cap H$ have dimensions $m_j-1,m_k-1$ by Lemma~\ref{lem:five}. Their intersection has dimension at least $m_j+m_k-2-(f-4)\ge m_j-2$ and is negative definite. On its orthogonal complement the two spaces still pair with rank at least one, since each contains a positive vector. This contradicts rank at most $m_j-2$. The first bounds of the theorem now suffice.

It remains to treat $e=0$. For the $h$ remaining indices put $D_j=V_j^\perp\cap H$, a negative space of dimension at most $f-5$. It contains the distinct planes $N_i^j$ for $i\ne j$ among these indices. The following bounds suffice, since $c\le\min(f-5,10-f)$:
\[
\begin{array}{c|rrrrr}
 f &5,6&7&8&9&10\\ \hline
 h\text{ at most}&1&2&3&4&5
\end{array}
\]
For $f\le6$ even one such plane is impossible, and for $f=7$ there is room for at most one.

Here are the combinatorics for the remaining columns. At each $i$ group the other indices by equality of $N_i^j$. For each $j$ form a graph $G_j$ on the other indices, drawing $i\to k$ when $i$ groups $j,k$ together. Each arrow gives $N_i^j\perp N_k^j$, since $N_i^j=N_i^k\perp V_k$. For $f=8$ two orthogonal planes in $D_j$ are impossible. Four indices would give such a pair by the pigeonhole principle.

For $f=9$ the underlying graph of each $G_j$ has maximum degree one. Two neighbors would give equal planes, both orthogonal complements of the middle plane in dimension four. Suppose we take five indices. Then each index splits the other four into two pairs. Every arrow is reciprocated since each vertex of each $G_j$ has outdegree one. Therefore every pair of indices belongs to a unique triple in which each index groups the other two together. This would partition ten pairs into sets of three.

For $f=10$ no $G_j$ contains an undirected triangle or four-cycle. A triangle needs six dimensions. In a four-cycle the opposite pairs each span at least three dimensions, and the two spans are orthogonal. Suppose we take six indices. No $i$ groups four others together: in any three $a,b,c$ of that group, $a$ must separate $b,c$, or $i,a,c$ form a triangle in $G_b$. For a group of four this would require $a$ to separate the other three in pairs, impossible. Thus every split is into parts of sizes three and two.

Call a triple \emph{full} when all three indices group the other two together. Let $t_r$ count triples in which exactly $r$ of the three group the other two together. Then
\[
              \sum r t_r=6\left(\binom32+\binom22\right)=24 .
\]
These choices give 48 arrows. Each underlying graph has at most five edges, since a cycle has length at least five and any chord of a five-cycle gives a triangle. Thus at least $48-30=18$ edges are doubled. A triple contributes $\binom r2$ doubled edges, giving
\[
                  18\le\sum\binom r2 t_r
                       =12+\tfrac32t_3-\tfrac12t_1 .
\]
Two full triples cannot share a pair $i,j$. Otherwise, writing their third indices as $k,l$, the vertices $i,j,l$ form a triangle in $G_k$. Each vertex therefore lies on at most two full triples, so $t_3\le4$. We must have equality, every vertex lies on two full triples, and $t_1=0$.

The pairs missed by the four full triples form a perfect matching. Let $i,j$ be matched. At each other $k$, its two full triples use different parts of its split, since neither part has size four. Thus $k$ separates $i,j$. Since $t_1=0$, index $i$ groups $k$ with $j$ exactly when $j$ groups $k$ with $i$. The two indices grouped with the partner are therefore the same for $i$ and $j$. Call these two indices $u,v$. At $i$ the part containing $j$ has size three, and one full triple at $i$ uses two members of that part. They must be $u,v$, since the pair $i,j$ is missed. Apply the same argument at $j$. Thus both $i,u,v$ and $j,u,v$ are full, sharing the pair $u,v$, a contradiction.
\end{proof}

\subsection{The exterior-square bound in all dimensions}

\begin{theorem}\label{th:exterior}
For $d\ge10$ the number of components in Theorem~\ref{th:many} satisfies
\begin{equation}\label{eq:bound}
                      b\le\frac{(d+2)(3d-8)}{24}.
\end{equation}
\end{theorem}

\begin{proof}
We work with the Lorentz spaces of the branches and their planes, so the ambient negative index $n$ can be reduced when the spaces fit into a smaller Lorentz space. Put $F(q)=\binom q2-11q/6$. We prove $4b\le F(n+1)$ by induction beginning at $n=10$, which follows from Theorem~\ref{th:sharp}. Assume $n>10$ and $b\ge2$.

At each $i$ write $U_i,W_i$ for the two choices of $N_i^j$, using one plane twice if there is only one. If the planes meet in a line or agree, a common negative unit vector is orthogonal to all other $V_j$. Delete $i$ and pass to the orthogonal complement of this vector. The induction applies since $F(n+1)-F(n)=n-11/6>4$. We may thus suppose $U_i\cap W_i=0$ for every $i$, ruling out round components.

First take the $h$ spaces of dimension at least six. If $h=0$ then $4b\le n$ by Theorem~\ref{th:sharp}, so suppose $h>0$. Let $q$ be the dimension of their sum and $\mathcal L$ the sum of their exterior squares. We claim
\begin{equation}\label{eq:growth}
                 \dim\mathcal L\ge4h+\frac{11}{6}q .
\end{equation}
The four-dimensional space $U_i\wedge W_i$ annihilates all other exterior squares and pairs with rank four on $\bigwedge^2 V_i$. Thus each extra component contributes at least four dimensions to $\mathcal L$, even after the span of the original spaces has stopped growing.

More precisely, insert the spaces in any order. At an insertion write $m=\dim V_i$, let $J$ be the sum of the preceding spaces and put $E=V_i\cap J$, of dimension $m-r$. The increase in the original span is $r$. The increase in exterior dimension is at least
\[
           \binom{m}{2}-\binom{m-r}{2}=\frac{r(2m-r-1)}2,
\]
because $\bigwedge^2 V_i\cap\bigwedge^2 J=\bigwedge^2 E$ by extending a common basis. For $2\le r\le m$ this is at least $4+11r/6$: the difference is concave in $r$, and the inequality holds at both ends for $m\ge6$.

When $r=1$ we may count at least two more dimensions from $\bigwedge^2 E$. Indeed the restriction $V_i\to E^*$ by the pairing has kernel of dimension one. The images of $U_i,W_i$ each have dimension at least one and together span at least three dimensions. Their mixed wedges in $\bigwedge^2 E^*$ span at least two dimensions: take two independent vectors from one image and a third outside their plane from the other. These functionals vanish on the preceding exterior squares wherever defined, as they are restrictions of $U_i\wedge W_i$. Thus at least two dimensions inside $\bigwedge^2 E$ are new. The total increase is at least $m+1$, sufficient for $r=1$. This proves \eqref{eq:growth}, including the case $r=0$ already considered.

Finally, the $e$ five-dimensional spaces contribute ten dimensions each in the exterior square independently of $\mathcal L$, by Lemma~\ref{lem:five} and nondegeneracy. We have
\[
              4h\le F(q),\qquad
              4h+\frac{11}6q+10e\le\binom{n+1}{2}.
\]
If $e\le n+1-q$, use the first inequality and $F(k+1)-F(k)=k-11/6\ge4$ for $k\ge q\ge6$. Otherwise use the second and $6e\ge 11(n+1-q)/6$. Either gives $4(h+e)\le F(n+1)$.
\end{proof}

\begin{corollary}\label{cor:total}
For an arbitrary rational distance set $S\subset\R^d$, the sum of the degrees of all geometrically integral curves meeting $S$ infinitely often is at most
\[
   b_d(2D_{d+1})^d,\qquad
   b_d=\begin{cases}
       \lfloor (d+1)/2\rfloor,&d\le9,\\
       \lfloor(d+2)(3d-8)/24\rfloor,&d\ge10 .
   \end{cases}
\]
In particular this bounds the total degree of the one-dimensional components of the Zariski closure of $S$, without an assumption on the dimension of the closure.
\end{corollary}

\begin{proof}
Any finite list satisfies the count of Theorem~\ref{th:sharp} or Theorem~\ref{th:exterior}, and Theorem~\ref{th:main} applies to each member. Each curve component of the complex Zariski closure meets $S$ densely outside the other components and is therefore defined over $\R$.
\end{proof}

\subsection{Finitely generated fields and global coverings}

Theorems~\ref{th:main}, \ref{th:arithmetic}, \ref{th:many}, \ref{th:sharp} and \ref{th:exterior} hold also for distances in any fixed finitely generated subfield $F$ of $\R$, replacing $\Q$ throughout by $F$. This is the field setting of \cite{Desai}. Indeed a smooth projective curve over $F$ with infinitely many $F$-points has genus at most one. To recall the deduction, embed a positive-genus curve in its Jacobian using a rational base point. The group of $F$-points of the Jacobian is finitely generated by Mordell--Weil over finitely generated fields. By Mordell--Lang \cite[Theorem~3.4.2.1]{BGT}, infinitely many points on the curve would put a translate of a positive-dimensional abelian subvariety on it, by taking Zariski closures. It must then be a curve of genus one. This replaces both uses of Faltings' theorem. The geometric part of the space-curve classification used in Lemma~\ref{lem:five} starts with the even pairing on the conformal lift and a rational normalization, as in \cite[\S\S4--6]{Space}. These are already available over $F$. The remaining arguments use the given real embedding, including the Galois argument in Proposition~\ref{prop:immersed}. We return to $\Q$ for the remaining results.

\begin{corollary}\label{cor:global}
Assume weak Bombieri--Lang over number fields. In each fixed dimension every rational distance set lies on a bounded number of rational curves of bounded degree. More precisely it admits a rational distance extension consisting of a bounded finite set and images of the covers in Theorem~\ref{th:many} with maps of bounded degree. The number of infinite curve components of that extension is bounded as in Theorem~\ref{th:sharp} for $d\le9$ and otherwise satisfies \eqref{eq:bound}.
\end{corollary}

\begin{proof}
Apply Zhang and Yang \cite[Theorem~1.2]{ZY} to extend the set first. Each nonconstant map there gives infinitely many points, and its image closure is geometrically integral. Use Theorems~\ref{th:main} and \ref{th:many} on the distinct image closures. The affine degree is bounded by the degree of the original map, and the conformal lift at most doubles that bound. Each cover has degree at most four. Every real point of each conformal curve is on its real branch by the proof of \eqref{eq:explicit}. The remaining exceptional points can be covered by lines when only a geometric covering is sought.
\end{proof}

\section{Integer distances and small diameter}\label{sec:diam}

Put
\[
                   u(H)=\frac{\log H}{\log\log H},\qquad H\ge16 .
\]
A noncollinear set of $n$ points at integral distances in the plane has log diameter at least of order $\log n\log\log n$ unconditionally \cite[Corollary~1.7]{GIP}. For higher dimensions \cite[Theorem~1.4]{Clusters} used weak Bombieri--Lang and an upper bound on elliptic curve ranks. We can remove the rank hypothesis. We then determine, under an additional unit equation estimate, how many curves can simultaneously carry large parts of the set.

\begin{theorem}\label{th:rankfree}
Assume weak Bombieri--Lang over number fields. If $S\subset\R^d$ is a noncollinear set at integral distances of diameter at most $H$, then
\[
                         |S|\le\exp(O_d(u(H))).
\]
\end{theorem}

For the next result use also this uniform unit estimate. In number fields of bounded degree let $\Sigma$ be a set of finite places. For $2\le n\le4$ and every $\delta>0$, the number of solutions of
\[
                          x_1+\cdots+x_n=1
\]
in $\Sigma$-units with no nonempty vanishing subsum is $O_\delta(\exp(\delta|\Sigma|))$, uniformly over the fields and the sets of places. Dependence on the degree bound is understood. We take this as an explicit hypothesis. It is a special case of the conditional result of Goel \cite[Corollary~1.2]{Goel} under the effective truncated inequality \cite[Theorem~A]{VO}. The latter inequality with empty divisor also implies weak Bombieri--Lang as explained in \cite[Section~11]{Clusters}.

\begin{theorem}\label{th:packing}
Assume weak Bombieri--Lang over number fields and the uniform unit estimate above. Let $S\subset\R^d$ have integral distances and diameter at most $H$. For every $\epsilon>0$, all but $O_{d,\epsilon}(\exp(\epsilon u(H)))$ points lie on the real branches of $b$ rational curves of bounded degree and $\ell$ lines, where the $b$ curves have exactly two geometric points over infinity, both nonreal, and
\begin{equation}\label{eq:dimension}
                     \ell\le1,\qquad 2b+\ell\le d.
\end{equation}
Each selected nonlinear branch has the following additional property. \emph{All} points of $S$ outside it lie in a single affine subspace of codimension at least two, or there is at most one such point. For a selected line, all points off the line lie on a single sphere with center on the line in a hyperplane perpendicular to it.

If $2b+\ell=d$ with $d\ge2$, the nonlinear branches are circles with common center in mutually orthogonal two-planes. For $\ell=1$ the line passes through their center perpendicular to these planes and all the radii are equal. In the equality case the only possible point of $S$ outside the selected branches is the common center, and this can occur only for $\ell=0$.

For every $d\ge2$ there are examples attaining $b=\lfloor d/2\rfloor$ and $\ell=d-2b$ in which each of these components carries at least $\exp(c_d u(H))$ points for some $c_d>0$ and arbitrarily large $H$. The examples are unconditional.
\end{theorem}

Here and below a bound on degrees depends only on $d$. For example, in general position in dimension $d\ge3$, if $|S|\ge\exp(cu(H))$ for a fixed $c>0$ and $H$ is sufficiently large, there is a single two-pole branch containing all but at most $d-1$ points. To see this, apply the theorem with $\epsilon<c$ and note that a line contains at most two points, while a codimension-two affine subspace contains at most $d-1$.

\subsection{Height and counting estimates}

After translation and the frame change we may take the coordinates of the original points to be integers of size $H^{O_d(1)}$, with metric of rational coefficients of height $H^{O_d(1)}$. Indeed choose the vectors $v_i$ as before, put $A=(2\langle v_i,v_j\rangle)$, and use
\[
               z_x=\operatorname{adj}(A)(2\langle v_i,x\rangle)_i .
\]
The entries before taking minors are integral and $O(H^2)$ by polarization. In these coordinates the metric matrix is $A/(2\det(A)^2)$. Use the corresponding rational change also on any extension furnished by Zhang and Yang. The sets of zero or one point can be omitted.

We give the height details for rational curves to keep the dependence on the varying set explicit. Height for a rational coefficient is the larger of the absolute values of its numerator and denominator in reduced form. For a tuple of integral coefficients use the maximum of one and their absolute values.

\begin{lemma}\label{lem:uniform}
Let a rational curve of bounded degree over $\Q$ contain sufficiently many distinct smooth integral points of height $H^{O(1)}$. Mark three of them. It then has a birational presentation by coprime homogeneous integral forms of bounded degree and height $H^{O(1)}$. If the marks belong to the rational distance set of Proposition~\ref{prop:forms} and the metric has polynomial height, its conformal presentation $P$ can be chosen with the same height bound.
\end{lemma}

\begin{proof}
For the first claim use \cite[Lemma~10.1(ii)]{Clusters}, marking three smooth points. Recall the argument. If $b_0$ bounds the degree, more than $b_0^2$ points determine the space of degree-$b_0$ equations of the curve by B\'ezout. These equations cut out the curve set-theoretically, by projection to a plane separating any external point. A basis has polynomial height by taking minors of bounded size. In the bounded coefficient space with the three marks, the normalization and the map in the coordinate sending the marks to $0,1,\infty$ are given on finitely many locally closed charts by regular functions. One obtains the charts by normalizing the reduced generic curve, spreading the finite birational map, the smooth source and the three marked sections on a nonempty open, and applying Noetherian induction to the complement. On such a chart the map is given by binary forms with coefficients regular after restricting to affine opens. Clearing denominators costs a bounded power of $H$.

Lift the affine presentation to the quadric and cancel the common factor. The degrees stay bounded. Factors and quotients have polynomial height by clearing denominators, Gauss' lemma and the root bound for univariate polynomials. This gives a primitive vector $P_0$ unique up to a scalar, in the chosen parameter. To fix the scalar, take one of the marked points $b$ from the distance set used in Proposition~\ref{prop:forms}. At its marked parameter, divide the vector of forms by the value of its first coordinate. By Lemma~\ref{lem:anchors} this differs from a presentation satisfying \eqref{eq:polar} by a rational square. The height bound persists.
\end{proof}

\begin{lemma}\label{lem:count}
Let a nonconstant map from $\PP^1$ to projective space be given by coprime integral forms of bounded degree and height $H^{O(1)}$. Count rational parameters with integral affine image of height $H^{O(1)}$.
\begin{enumerate}
\item With at least two distinct geometric points over infinity the count is $\exp(O(u(H)))$.
\item With at least three such points the count is $O_\epsilon(\exp(\epsilon u(H)))$ under the uniform unit estimate, for every $\epsilon>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $G,F_1,\ldots,F_r$ for the forms, with denominator $G$. At a counted parameter $[v:w]$ in coprime integers, $v,w$ have size $H^{O(1)}$ by the rational root test on a nonzero $F_i-x_iG$. Also $G(v,w)$ divides a fixed nonzero integer of size $H^{O(1)}$. Indeed the forms generate the unit ideal on each of the two charts over $\Q$. Bounded-degree B\'ezout identities, cleared by bounded minors, put fixed nonzero integer multiples of powers of $v$ and $w$ in the ideal. Use divisibility of each $F_i(v,w)$ by $G(v,w)$ and coprimality of $v,w$.

As in \cite[Lemma~10.3]{Clusters}, make a bounded integral unimodular change so that $G(1,0)=a\ne0$. In the splitting field of $G$, of bounded degree, write
\[
              a^{e-1}G(v,w)=\prod_{j=1}^e(av-\beta_j w),
                   \qquad e=\deg G.
\]
The $\beta_j$ are algebraic integers with all conjugates of size $H^{O(1)}$. Each factor divides a fixed nonzero rational integer $N$ of size $H^{O(1)}$. The number of ideal divisors is at most $\tau(|N|)^{[K:\Q]}$ in the splitting field $K$, by prime factorization. Here $\log\tau(|N|)=O(u(H))$. This follows by treating the primes below $\sqrt{\log H}$ trivially and bounding the total multiplicity above that threshold. For a given ideal there are $(1+\log H)^{O(1)}$ possible generators of the indicated size. Their logarithms lie in a box of side $O(\log H)$ by the norm bound, and unit logarithms modulo torsion are uniformly separated by Northcott finiteness in bounded degree. Torsion is uniformly bounded as well. Two distinct factors recover $(v,w)$.

For (ii), choose three distinct linear factors. Outside the places over $N$, $a$ and the norms of the three nonzero differences of their $\beta_j$, all three values and these differences are units. There are $O(u(H))$ excluded places by the same prime count. The linear relation among the three forms, with coefficients the signed differences, gives two units summing to one after division by one term. The ratio determines $[v:w]$. Take $\delta$ small enough in the unit estimate.
\end{proof}

\subsection{Components with many integral points}

Use the extension from Zhang and Yang in the integral frame above. It has boundedly many image curves of bounded degree and a bounded exceptional set. Each image curve meets the extension infinitely often and has normalization $\PP^1$ by Theorem~\ref{th:main}. Discard the boundedly many singular points for the purpose of counting. The original points on the smooth loci have rational parameters. Whenever there are sufficiently many of them, Lemma~\ref{lem:uniform} applies with marks from the original set.

If a component has only one geometric point over infinity, it is a line. To see this, the point is real, so the conformal curve passes through $[Z_\infty]$ at a real parameter. In general, a real pole gives this point by positive definiteness. Conversely the affine coordinates can have no pole where the first entry of $P$ is nonzero, and if they are all regular the conformal point is affine. By Lemma~\ref{lem:anchors}, applied to the extension, the first entry is a square. Thus the affine squared distance is a square in $\Q(t,s)$ by \eqref{eq:polar}. Send the sole pole to infinity on the parameter line. Now the affine map $X$ is polynomial. For general fixed real $s$ let $g_s(t)$ be a polynomial square root of $q(X(t)-X(s))$, with common positive leading coefficient. For two such parameters
\[
 (g_s-g_{s'})(g_s+g_{s'})=q(X(t)-X(s))-q(X(t)-X(s')) .
\]
The right side has degree at most $\deg X$, whereas the sum has degree $\deg X$. Thus the difference is constant. Evaluation at $t=s'$ shows that the distances between the general image points are absolute differences of real constants. Equality in the triangle inequality forces collinearity, proving the assertion.

\begin{proof}[Proof of Theorem~\ref{th:rankfree}]
On a nonlinear component use Lemma~\ref{lem:count}(i). For a line containing two points of the original set, choose an off-line point from that set by noncollinearity. Use signed arclength $t$ and take the first two points to have coordinates $0,l$ with $l>0$. If the off-line point has distances $r_0,r_l$ to these, put $b=l^2+r_0^2-r_l^2$. An original point on the line has integral coordinate $t$ and integral distance $m$ to the off-line point. As in \cite[Proposition~1.5]{GIP},
\[
                  (2lm-2lt+b)(2lm+2lt-b)=4l^2r_0^2-b^2 .
\]
The right side is a positive integer at most $4H^4$ and the factors determine $t$. The divisor estimate completes the proof.
\end{proof}

\begin{lemma}\label{lem:extra}
Suppose a component has at most two geometric points over infinity. Under the uniform unit estimate it contains at most $O_{d,\epsilon}(\exp(\epsilon u(H)))$ original points in either of the following cases.
\begin{enumerate}
\item The component has two poles and some original point off its real branch belongs to an external class different from that of $\infty$.
\item The component is a line and the original points off the line give two different external classes.
\end{enumerate}
\end{lemma}

\begin{proof}
It suffices to consider sufficiently many smooth original points. Two poles must be a nonreal conjugate pair by real injectivity on the conformal curve. In this case $\infty$ is external and the two poles are exactly its odd pair. Indeed they are the two zeros of the first entry of $P$, of degree $2m$ with $m$ odd. A line has its one real pole.

Use \eqref{eq:pair} for the external original points in question. The quadratics can be chosen of height $H^{O_d(1)}$. The presentation in Lemma~\ref{lem:uniform} gives these height bounds for $H_y$ since the external points under consideration have bounded height of this form. Factor as in that lemma and normalize the quadratics to take value one at a smooth marked parameter of the original set. This differs from \eqref{eq:pair} by square factors only.

In case (i), take the double cover for the second class. It is a conic, branched at a pair disjoint from the poles. The two poles have four distinct geometric preimages. The conic has a rational point of height $H^{O_d(1)}$ above the mark just used. Parametrize by lines through it, giving a degree-two parameter map of polynomial height. Compose with the affine coordinate map of the component. All original smooth points lift by Lemma~\ref{lem:anchors}. Lemma~\ref{lem:count}(ii) now applies.

In case (ii), use the signed arclength $t$ in the proof of Theorem~\ref{th:rankfree}. For the two off-line points take their respective projections $b_i$ and positive squared heights $c_i$ for $i=1,2$. These have rational height $H^{O(1)}$ by the same calculation. The polynomials $(t-b_i)^2+c_i$ have disjoint roots, since their odd pairs specify the two distinct classes. At a counted point let $m_i$ be the two integral distances and put
\[
 u_i=m_i+t-b_i,\qquad v_i=m_i-t+b_i .
\]
We have
\begin{equation}\label{eq:units}
             u_iv_i=c_i,\qquad u_1-v_1-u_2+v_2=2(b_2-b_1).
\end{equation}
The four variables are units outside the primes dividing the denominators of the $b_i$ and the numerators and denominators of the $c_i$. We may include also the primes of the right side when nonzero. There are $O(u(H))$ such primes.

Move all nonzero terms to the left of the linear equation in \eqref{eq:units}. Take a minimal vanishing subsum containing $u_1$ and divide by $u_1$. The uniform estimate gives $O_\epsilon(\exp(\epsilon u(H)))$ possibilities for the ratios in this subsum, treating a two-term subsum directly. Each ratio with $u_1$ determines only boundedly many $t$. Indeed, on the connected degree-four cover given by $m_i^2=(t-b_i)^2+c_i$, the involution changing the sign of $m_1$ takes $u_1$ to $-v_1$ and fixes $u_2,v_2$. Thus neither of the latter is proportional to $u_1$, while $v_1/u_1=c_1/u_1^2$ is nonconstant. All these functions and ratios have bounded degree, since $t,m_1,m_2$ have at most simple poles at the four points over infinity and no other poles. This proves (ii).
\end{proof}

\subsection{Orthogonal planes and the equality case}

\begin{proof}[Proof of Theorem~\ref{th:packing}, upper bound]
Work first in the affine span of dimension $r$, with its Euclidean inner product. A collinear set is covered by one line, and in that case there is no condition to check off it. In the extension used above, keep only the components with more than
\[
                         C_{d,\epsilon}\exp(\epsilon u(H))
\]
smooth original points, where the constant is sufficiently large in the preceding lemmas. The resulting loss, including all the singular and exceptional points, is within the asserted bound. By Lemma~\ref{lem:count}(ii) the retained curves have at most two geometric poles. At most one is a line, since the branches of two lines meet at infinity, contrary to Theorem~\ref{th:many}. For that line, if present, Lemma~\ref{lem:extra}(ii) puts every point off it into a single class. The two roots of $(t-b)^2+c$ specify the foot $b$ and squared height $c$ uniquely. This is the claimed sphere condition.

For each retained nonlinear component $i$ there are exactly two poles. By Lemma~\ref{lem:extra}(i) every original point off its branch belongs to the class of $\infty$. If this class is a single ray then it consists of $\infty$ alone. The original set lies on this branch and there is no other retained component. This gives the bound since $r\ge2$. Otherwise the class determines a negative two-plane $N_i$ as in Section~\ref{sec:quadratics}. We have
\[
                   N_i\subset V_i\cap Z_\infty^\perp ,
\]
where $V_i$ is the linear span of the conformal presentation. For every other retained component $j$ we have $V_j\perp N_i$. Indeed the pairing with each vector of $N_i$ vanishes on more distinct parameters of $P_j$ than its degree, by disjointness of the real branches and the choice of the threshold. This proves in particular that the planes $N_i$ are pairwise orthogonal.

The quotient $Z_\infty^\perp/\R Z_\infty$ is negative definite of dimension $r$. In coordinates its projection sends $(0,v,h)$ to $v$, and its form is $-2q$. The planes $N_i$ project to mutually orthogonal two-planes $E_i$. For each $i$ every original point outside its branch has the same orthogonal projection $a_i$ onto $E_i$, since orthogonality to $(0,v,h)$ means $2q(v,x)=h$. This proves the assertion on codimension. The entire affine part of each other retained branch satisfies the same equations. Thus a retained line contributes a further orthogonal direction and $2b+\ell\le r\le d$.

Suppose now that $2b+\ell=d\ge2$. When $d=2$, the only nonlinear component is a circle by \cite{SdZ}, and the pole computation below shows that all points outside it are at its center. This also handles the single-ray case above, where there are no points outside it. For larger $d$, translate the origin so that all $a_i=0$. If a line occurs, take the origin at the center of its transverse sphere. This point lies on the line, so all its projections to the $E_i$ are already zero in the translated coordinates. Every retained nonlinear branch $i$ now lies in $E_i$. Indeed the other planes impose zero projections and, if there is a line, the transverse hyperplane contains the whole branch by the same degree argument. Each branch is a circle by \cite{SdZ}.

For clarity, on a circle of center $o$ and radius $R$ the conformal lift in its plane is given by
\[
 (1,x,q(x))=(1,x,2q(o,x)+R^2-q(o)).
\]
Thus the conformal curve is itself a conic. Both $H_y$ for an external original point and $H_\infty$ have degree two. Belonging to the same class makes them proportional. Their ratio is the squared distance to $y$ on the circle, so $y$ projects to the center of that circle. In dimension greater than two at equality there is always another retained branch. Its original points show that each center is the origin in our coordinates. In dimension two any off-circle point must itself be the center. In the case of a line, its transverse sphere gives equal radii. Finally, a point outside every circle has zero projection onto each circular plane in coordinates centered at the common center. This leaves only the center itself, or the selected line if there is one.
\end{proof}

\subsection{Configurations attaining the bound}\label{sec:examples}

\begin{proof}[Proof of Theorem~\ref{th:packing}, examples]
Write $d=2b+\ell$ with $\ell\in\{0,1\}$. Take circles of radius $1/\sqrt2$ about the origin in $b$ mutually orthogonal coordinate two-planes. When $\ell=1$ use the remaining axis as a line. The distance between points on distinct circles is one.

Let $P$ be the product of the first $k$ primes $p\equiv1\pmod8$. Each is a product $\pi_p\bar\pi_p$ of distinct conjugate primes in $\Z[\sqrt{-2}]$, by quadratic reciprocity and the Euclidean algorithm. For the latter, rounding the two coefficients gives norm error at most $3/4$. For each subset $J$ of these primes put
\[
               \beta_J=\prod_{p\in J}\frac{\pi_p}{\bar\pi_p},
                  \qquad s_J=\prod_{p\in J}p .
\]
In complex coordinates on each plane use the $2^k$ points $\beta_J^2/\sqrt2$. They are distinct by unique factorization. Both coefficients of $\beta_J$ in the integral basis have denominators dividing $P$. Thus on the same circle
\[
        \frac{|\beta_J^2-\beta_K^2|}{\sqrt2}
                  =\sqrt2\,|\operatorname{Im}(\beta_J\bar\beta_K)|
\]
is rational with denominator dividing $P^2$. On the line use the $2^k$ distinct coordinates
\[
             t_J=\frac{s_J-(2s_J)^{-1}}{2},
               \qquad \sqrt{t_J^2+1/2}=\frac{s_J+(2s_J)^{-1}}{2}.
\]
The second expression is the distance to every point on every circle. Dilating by $4P^2$ makes all distances integral, with diameter at most $H=8P^3$. The prime number theorem in arithmetic progressions gives $\log P=O(k\log(2k))$, whence $2^k\ge\exp(c_d u(H))$ for a fixed $c_d>0$ and large $k$. For $\epsilon<c_d$, any covering as in the theorem must contain each of these components for large $k$, since distinct bounded-degree curves have bounded intersection. This completes the proof.
\end{proof}

\subsection{Finite checks of the examples and partitions}

The accompanying program \texttt{verify.py} uses integer and rational arithmetic. It checks the two values of $x$ in Section~\ref{sec:example}, the map and the doubling calculation there, and every distance in the preceding construction for $1\le k\le5$ and $2\le d\le9$. Starting with the biform in Lemma~\ref{lem:five}, it verifies the indicated minor modulo $11$. It also checks all $8^5$ systems of partitions for five indices, and all $10^6$ systems of splits of sizes three and two for six indices. Every system fails the corresponding graph condition of Theorem~\ref{th:sharp}. The proofs above are independent of this enumeration.

\needspace{9\baselineskip}
\section*{Acknowledgment}

I asked that ideas from recent work in arithmetic be tested on elementary geometric problems. The question about the genus of the image curve arose in studying the diameter of integer distance sets. I thank Astra, an AI assistant from OpenAI, for identifying this question, developing the proofs, checking the examples and writing the manuscript. For this revision Astra developed the interpolation and degree estimates for power loci, the applications to linear spans and curve degrees, and the stronger bounds for several components.

\end{document}